\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Two overlapping triples in union-closed families and a sharp 137-set bound},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={union-closed sets, Blok, Frankl conjecture, overlapping triples, marked frequency}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rev}{782435c10c801c827ce650c4c2587f2c34072637f697d10e9ea1824675dbd7e7}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}

\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries Two overlapping triples in union-closed families\\[3pt]and a sharp 137-set bound}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 30 December 2026\par
\noindent{\small Southwest Petroleum University \enspace $\cdot$ \enspace
\href{https://orcid.org/0009-0009-0442-9959}{ORCID 0009-0009-0442-9959}}\par\medskip
\hrule\smallskip
\newcommand{\ep}{\varnothing}
\newcommand{\tagset}{\mathcal T}
\newcommand{\defi}{\operatorname{def}}
\begin{abstract}
How small can a union-closed family be if its only three-element
members are $abc$ and $abd$, and each of these four points occurs
in fewer than half its members? We obtain a minimum of 137 sets,
attained on twelve points. With at most eleven points the minimum
is 153, as in Blok's construction. With at most ten it is 201, and
nine points are impossible. More generally, if the two triples
are present and each marked point is absent from at least $k$ more
sets than it belongs to, then at least $82+55k$ sets are needed
for every positive integer $k$. We classify families attaining $82+55k$ and
determine their least possible maximum frequency outside the four
marks in terms of Frankl's problem on $k+2$ sets.
\end{abstract}
\noindent{\small\textbf{Status.} Primarily AI-generated with OpenAI Codex.
Human checking and understanding are partial. This preprint has not
undergone independent human peer review.}

\section{The question and the finite correction}
We work with a finite family $H$ of distinct finite sets, called rows.
It is union-closed if the union of any two rows belongs to $H$.
We abbreviate $\{a,b,c\}$ to $abc$, and similarly for other rows.
Suppose that $abc,abd\in H$, where $V=abcd$ has four distinct
\emph{marks}. Write $N=|H|$, let $d_i$ be the number of rows containing
$i$, and put $\defi_i=N-2d_i$. The number of points is $|\bigcup H|$.

Blok~\cite{blok,answer} asked for just these two triples with all
four marks below half, and proposed that his 153-row example might
be smallest. The number of available points matters.
\begin{theorem}\label{frontier}
If the only triples are $abc,abd$ and $\defi_i\ge1$ for all $i\in V$,
the least possible $N$ is as follows.
\[
\begin{array}{c|cccc}
\text{point budget}&\le9&10&11&\ge12\\ \hline
\text{minimum}&\text{impossible}&201&153&137
\end{array}
\]
\end{theorem}
The minimizing examples have an exterior point above half.
They therefore leave Frankl's union-closed sets conjecture open.
We first drop the restriction on other triples.
\begin{theorem}\label{finite}
Fix an integer $k\ge1$ and suppose $\defi_i\ge k$ for all four marks.
Then $N\ge82+55k$, with equality possible for every $k$.
If $\ep\notin H$, the sharp bound is $136+55k$.
\end{theorem}

For $k=0$ the first conclusion requires that the internal rows,
those contained in $V$, be precisely
\[
 P=\{\ep,abc,abd,abcd\}.
\]
We prove it under this assumption. The empty-row-free bound applies
also at $k=0$ without this assumption.
Writing $d=\max_{i\in V}d_i$, we obtain
\begin{equation}\label{freq}
 \frac dN\ \ge\ \min\left\{\frac12,\frac{27}{55}+\frac{41}{55N}\right\}.
\end{equation}
Indeed for $2d<N$ take $k=N-2d$ in Theorem~\ref{finite}.
The second expression is exact for every $N=82+55k$, $k\ge1$.

\paragraph{Earlier results.}
Blok~\cite{blok} gave the weights $31,31,24,24$ and the lower
bound $27/55$. Long~\cite[Theorem~1 and Tables~1, 3 and 4]{long}
proved strictness and gave limiting constructions in a classification
of triple systems, where this pair is case $D_2$. Long also credits
Project Zeta's \emph{Two overlapping three-element members} for
the two-triple infima~\cite[reference 10]{long}. Our argument uses
the same weights. The correction in~\eqref{freq} comes from two
different sections which must have positive cost. Keeping track
of how their exterior parts combine will give the equality cases,
the point budgets and an exact reduction to a smaller frequency
problem.

\section{Local signs and a forced full section}
For each exterior set $X\subseteq(\bigcup H)\setminus V$ the section
$B_X=\{T\subseteq V:X\cup T\in H\}$ is union-closed and stable under
adjoining rows of $P$ by union. We call $X$ a tag, active when
$B_X\ne\ep$. Unions of rows from $B_X,B_Y$ lie in $B_{X\cup Y}$.
For a section $B$ let $b_i=2d_i(B)-|B|$ be its bias. Define
\[
 C=(b_a+b_b)/2,\qquad D=(b_a+b_b+b_c+b_d)/2,\qquad
 s=|B|+7C+24D .
\]
Here $C$ counts rows containing both $a,b$ minus those missing both,
and $D-C$ does the same for $c,d$. In particular $C,D$ are integers.
The cost $s$ equals $31(d_a+d_b)+24(d_c+d_d)-54|B|$ in local counts.
With $J=\{abc,abd,abcd\}$ the important sections are
\[
 M=J\cup 2^{cd},\qquad L=J\cup2^{abc},\qquad
 R=J\cup2^{abd},\qquad F=2^V .
\]
\begin{center}
\begin{tabular}{crcrrr}
\toprule
$B$ & $|B|$ & $(b_a,b_b,b_c,b_d)$ &$C$&$D$&$s$\\ \midrule
$P$&4&$(2,2,0,0)$&2&2&66\\
$M$&7&$(-1,-1,1,1)$&$-1$&0&0\\
$L$&10&$(2,2,0,-6)$&2&$-1$&0\\
$R$&10&$(2,2,-6,0)$&2&$-1$&0\\
$F$&16&$(0,0,0,0)$&0&0&16\\ \bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{local}
If $C<0$ then $C=-1$, $B\supseteq M$ and $D\ge0$.
If $D<0$ then $B=L$ or $R$. Every cost is nonnegative, with zero
precisely for $\ep,M,L,R$.
\end{lemma}
\begin{proof}
Let $E,G$ be the rows missing both, respectively containing both,
of $a,b$. Write $h,\ell$ for the analogous counts for the tips $c,d$.
If $h=0$, every member of $E$ contains a tip, so adjoining the
corresponding triple adds exactly $ab$. This injects $E$ into $G$,
giving $D\ge C\ge0$. If $h>0$, union with a row on $ab$ forces $J$.

For $C<0$ we must have $|E|=4$, $G=J$. Adjoining $cd$ to the $h$
rows on $ab$ gives $h$ rows containing both tips, and $abcd$ is
one more since $ab$ is absent. Thus $D\ge0$ and $s\ge |B|-7$.

If $D<0$, we now have $C\ge0$. The row $cd$ is absent since it
would give $\ell\ge h$. Hence $|E|\le2$, as both singletons $c,d$
cannot occur. Since $|G|\ge3$ and $\ell\ge1$, we have $h\ge3$.
This forces $ab$ to occur (otherwise both singleton rows $a,b$ occur).
Now $|G|=4$ forces $h=4,\ell=1,|E|=2$ by $D<0$.
One singleton tip, say $c$, generates $2^{abc}$ together with the
rows on $ab$. Any row containing $d$ but missing $c$ must be $abd$,
since adjoining $c$ gives the unique row $abcd$ containing both tips.
This gives $L$ or, by symmetry, $R$. The table yields the claim.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{finite}]
Assume first $B_{\ep}=P$, allowing $k=0$. Summing $C,D$ gives
at most $-k,-2k$ respectively. Since $P$ contributes $2,2$, some
section has negative $C$ and another negative $D$. By Lemma~\ref{local}
one contains $2^{cd}$ and the other contains $2^{ab}$. Their tags
therefore have a union with section $F$. It follows that
\begin{equation}\label{bill}
 82=66+16\le\sum_X s(B_X)\le N-55k .
\end{equation}
Next let $k\ge1$ and $\ep\in H$. A negative-$D$ section exists by
the global sum. It contains the empty trace and hence every internal
row. Its only rows outside $P$ are singletons or pairs. An internal
singleton forces its mark to reach half by adjoining it to rows missing
it. An internal pair forces one endpoint to reach half by injecting
rows missing both into rows containing both. Thus $B_\ep=P$.

Finally insert a missing empty row. This increases every deficit
by one, giving $N+1\ge82+55(k+1)$ even if $k=0$.
\end{proof}

\section{All equality families}
Suppose $N=82+55k$ and the marks have deficits at least $k$, requiring
$B_\ep=P$ when $k=0$. Equality in~\eqref{bill} forces every marked
deficit to be $k$. There is exactly one full section. All other active
sections besides $P,F$ have zero cost. If $m,u,v$ count sections
$M,L,R$, summing $D,C$ and comparing the two tip counts gives
\[
 2-u-v=-2k,\qquad 2-m+2(u+v)=-k,\qquad u=v .
\]
Thus $m=5k+6$ and $u=v=k+1$.

Let $Z=(\bigcup H)\setminus V$. Every active section contains
the empty trace. Thus tags ordered by inclusion have sections
ordered by inclusion, and the unique full section is at $Z$.
Replace each nonempty proper active tag $X$ by its omission $Z\setminus X$.
\begin{proposition}\label{layout}
All equality families are given by the following rules.
Use $P$ at the empty tag and $F$ at $Z$. Assign disjoint groups of
$5k+6,k+1,k+1$ distinct nonempty proper omissions to $M,L,R$
respectively. Each group is closed under nonempty intersections.
No point belongs to omissions in two different groups.
Use no other active tags.
\end{proposition}
\begin{proof}
The three section types are pairwise incomparable. Joining two tags
of one type thus gives that type or $F$, and joining different types
gives $F$. Complementation gives the stated rules. Conversely these
rules ensure closure of every cross-union since $M,L,R$ are
union-closed and contain $P$. The table gives the counts.
\end{proof}
In particular the least possible number of exterior points at equality is
\begin{equation}\label{bits}
 B(k)=\lceil\log_2(5k+7)\rceil+2\lceil\log_2(k+2)\rceil.
\end{equation}
Indeed a group of $r$ omissions needs at least $\lceil\log_2(r+1)\rceil$
points of its own. On that many points use the binary masks
$1,\ldots,r$, closed under nonempty intersections. This proves
attainability in Theorem~\ref{finite}, including the empty-row-free
case by deleting the empty row at deficit $k+1$. For $k\ge1$ each
nonempty tag contains at least four exterior points, since the other
two groups each need at least two. Thus no extra triple occurs.

\section{What the next sixteen rows can buy}\label{near}
We explain why the optimum changes abruptly with the point budget.
Assume $B_\ep=P$ and marked deficits at least $k\ge0$.
Choose one full section as in~\eqref{bill}. For the rest of this
section sums omit it and the empty tag. Let $m$ now count sections
with $C<0$, including those larger than $M$. Let $u,v$ still count
$L,R$ and write $w=u+v$. For one of the remaining sections write
$I,A,B$ for the indicators of $C<0$, type $L$, type $R$ respectively.
Put
\[
 x=D+A+B,\qquad y=C+I-2(A+B),\qquad
 z=d_c(B_X)-d_d(B_X)-3(A-B).
\]
\begin{lemma}\label{balance}
We have $x,y\ge0$, $24x+8y\le s$ and, if $x=0$, $|z|\le3y$.
\end{lemma}
\begin{proof}
For $L,R$ all three variables vanish. Otherwise Lemma~\ref{local}
gives the signs and the cost inequality reduces to $|B_X|\ge C+8I$,
which holds since $C<0$ forces at least seven rows and $C=-1$.

Let $D=0$ off $L,R$ and take a nonempty section. It contains $abcd$.
In the notation of Lemma~\ref{local}, $h=0$ would give $C\ge0$ and
$\ell\ge1$, a contradiction. Thus $J$ is present. Between one and
four rows contain just $c$ of the two tips, and likewise for $d$.
This gives the last bound for $C>0$.

For $C\le0$ at least three rows miss $a,b$, so $cd$ is present.
Adjoining $cd$ to the rows on $ab$ accounts for all $\ell$ rows
containing both tips if $C=0$, and misses only $abcd$ if $C=-1$.
In the former case $ab$ must itself occur, so $|G|=4$. In the latter
case $|E|=4$ by Lemma~\ref{local}. In either case $|E|=4$.
The rows containing $c$ but not $d$ are now precisely those obtained
by adjoining $c$ to a row on $ab$, together with $abc$. Indeed
adjoining $cd$ to any such candidate identifies its part on $ab$
except for the possible exception $abcd$. The same description
holds for $d$ by symmetry, so $z=0$.
\end{proof}

The two bias sums and the cost bound give
\begin{align}
 w&\ge 2k+2+\sum x,\label{w}\\
 m&\ge k+2+2w+\sum y\ge5k+6,\label{m}\\
 \sum s&\le N-82-55k.\label{budget}
\end{align}
If $w=2k+2$ and $\sum y\le1$, then $\sum x=0$ and the global
$D$ is $-2k$. Thus all marked deficits equal $k$. The tip counts
agree, so $3|u-v|\le3\sum y\le3$ by Lemma~\ref{balance}. As $w$
is even, $u=v=k+1$. This applies whenever $m\le5k+7$.

\begin{proposition}\label{few}
Using fewer than $B(k)$ exterior points forces $N\ge98+55k$.
\end{proposition}
\begin{proof}
Suppose $N<98+55k$. By~\eqref{budget} we have $\sum x=0$ and
$\sum y\le1$. Any $w>2k+2$ would put the global $D$ at most
$-2k-1$ and subtract another 24 from the right of~\eqref{budget}.
Hence $u=v=k+1$ as above. There is just one full section, since
another would cost 16. The three groups counted by $m,u,v$ have
the property that any two tags from different groups give a full
section at their union. Indeed their sections contain two of
$2^{cd},2^{abc},2^{abd}$ on grounds covering $V$.
Each group's tags therefore lie strictly inside the unique full tag.
Taking omissions relative to that tag, the three supports are disjoint.
Counting as in~\eqref{bits} gives at least $B(k)$ exterior points.
\end{proof}
At $k=1$ we have $B(1)=8$. With at most eleven points this proves
$N\ge153$, also valid without the empty row by Theorem~\ref{finite}.

\section{Ten points and the three constructions}
Now impose the condition that there are no other triples, and let
$k=1$. First assume the empty row is present and the exterior ground
$Z$ has at most six points. Use the groups of the previous section
with omissions relative to all of $Z$, denoting their collections
by $\mathcal A,\mathcal L,\mathcal R$ respectively. Every tag of
these groups has size at least four. Indeed it is nonempty and its
section contains rows of sizes zero, one and two, so a smaller tag
would give an extra triple. No such tag equals $Z$ since its union
with another group must have a full section. Hence the omissions
are distinct singletons or pairs. By~\eqref{w} and~\eqref{m},
\[
 w\ge4,\qquad m\ge 3+2w\ge11,\qquad m\le12\Longrightarrow u=v=2 .
\]
With at most five exterior points only singletons could occur, ruling
this out. Thus $|Z|=6$.

Call a point shared if it belongs to omissions of at least two groups.
Two such omissions from different groups meeting at $i$ intersect
precisely in $\{i\}$. This forces a full section at $Z\setminus\{i\}$,
so $\{i\}$ cannot itself be a group omission.

\begin{lemma}
At least four points are shared.
\end{lemma}
\begin{proof}
Assume at most three. Put $U=\bigcup\mathcal A$,
$T=\bigcup(\mathcal L\cup\mathcal R)$ and $I=U\cap T$.
Four points support only ten singletons and pairs, so $|U|\ge5$.
If every point of $T$ is shared, the last two groups consist of at
least four pairs on at most three points, impossible.
Take an unshared $p\in T$. Then $|U|=5$ and $T=I\cup\{p\}$.

Inside $U$ there are at most $10+5-|I|$ possible omissions, since the
singletons from $I$ are forbidden. At most $1+|I|$ more contain $p$.
Thus $m+w\le16$, forcing $m\le12$ and $u=v=2$. One of the two last
groups avoids $p$, so its two omissions are pairs on $I$. Therefore
$|I|\ge3$. Now $U$ permits at most twelve omissions but already contains
at least $m+2\ge13$.
\end{proof}

The four distinct full sections thus forced give a fifth at $Z$ by
taking unions. Hence $N\ge55+66+5\cdot16=201$. If the empty row is
absent, insert it. This changes neither triples nor exterior points,
so the same impossibility holds up to nine points. On ten points
use Proposition~\ref{few} at deficit two, since $B(2)=9$. This gives
$N+1\ge208$.

\paragraph{Attainment.}
Number the exterior points by successive binary place values starting
at one. For a set of points its mask is the sum of these values.
Use $P$ at the empty tag. In the table, each entry specifies the
\emph{omissions} carrying the indicated section. All other tags
are inactive. Write $D_r$ for all masks on the first $r$ bits with
exactly two set bits, and $[a,b]$ for an integer interval.
\begin{center}
\begin{tabular}{ccccc}
\toprule
Points & $M$ & $L$ & $R$ & $F$\\ \midrule
10 & $(D_5\setminus\{3\})\cup\{8,16\}$ & $33,34$ & $36,3$ & $0,32,1,2,4$\\
11 & $D_4\cup\{1,2,4,8,7\}$ & $16,80$ & $32,96$ & $0,64$\\
12 & $\{16j:j\in[1,11]\}$ & $1,2$ & $4,8$ & $0$\\ \bottomrule
\end{tabular}
\end{center}
Intersection within a column stays in that column or lands in $F$.
Across columns it lands in $F$. For instance, on ten points the two
omissions in $L$ meet at mask 32, and any intersection between $M$
and the wings is empty or a singleton in $\{1,2,4\}$. These rules
prove union closure. Every nonempty tag has size at least four.
There are eleven $M$ sections and two each of $L,R$, giving
$121+16f$ rows with $f$ full sections and four deficits of one.
This proves Theorem~\ref{frontier}.

If extra triples are allowed, even ten points admit 153 rows.
Use $[1,7]\cup[33,36]$ for $M$, $8,40$ for $L$, $16,48$ for $R$
and $0,32$ for $F$. The same intersection rules hold, but two
extra triples now arise from the omissions 7 and 35, the only
three-bit masks as determined by their tags.

\section{Frequency outside the four marks}
For $n\ge2$ let $q(n)$ be the minimum, over union-closed families
of $n$ rows on arbitrary finite grounds, of the maximum point count.
Chains ensure the minimum exists. Let $p(k)$ be the least maximum
count of an \emph{exterior} point among the equality families of
Proposition~\ref{layout}.
\begin{theorem}
For all $k\ge0$ we have
\[
 p(k)=58+45k+10q(k+2).
\]
Thus every minimizer has an exterior strict majority. Requiring an
exterior count of at least $68+50k$ in every minimizer is equivalent
to Frankl's conjecture for families of $k+2$ sets.
\end{theorem}
\begin{proof}
Write $n=k+2$. Take the $n-1$ tags of type $L$, together with the
full tag. Project to the union of the omissions of this group.
The $n$ resulting sets remain distinct, since all deleted coordinates
are common to all the tags. They form a union-closed family $A$ by
the intersection rule. A point $i$ on this support misses just the
four base rows and ten rows for each omission containing it. Thus
\[
 d_i(H)=N-4-10(n-d_i(A))=58+45k+10d_i(A).
\]
Taking a point of largest count proves the lower bound.

Conversely take $A$ attaining $t=q(n)$. Its largest row is its ground.
Use complements of its rows other than the largest, on disjoint copies
of the ground, for the omissions in the $L,R$ groups. We need a
union-closed family $G$ of $5n-3$ sets on a third ground with
\[
 7(|G|-d_i(G))\ge10(n-t)
\]
at every point. Its nonempty complements give the remaining $5k+6$
omissions, ensuring the same upper bound for every exterior count.
For $n=2$ take a copy of $M$, of size seven and maximum count four.
For $n\ge3$ take the product of $A$ with the five-row family
$\{\ep,x,y,xy,xyzw\}$ on fresh points, forming all unions across
the two factors. Delete three inclusion-minimal rows successively,
each minimal at the time of deletion. A deleted row cannot be a union
of surviving rows, so closure persists and the top row remains.
On the first factor there are at least $5(n-t)-3$ absences per point,
which suffices when $n-t\ge1$ and the claim is trivial otherwise.
On the second there are at least $2n-3$ absences and
$7(2n-3)\ge10(n-1)$ for $n\ge3$. This proves equality.

Finally $q(n)\ge1$ gives the strict majority, and
$p(k)\ge68+50k$ is equivalent to $2q(n)\ge n$.
\end{proof}
For example $q(3)=2$ since some nonempty row differs from the top
and a chain starting with $\ep$ attains two. Hence every 137-row
minimizer has an exterior point in at least 123 rows, sharply.

\section{Verification and scope}
\small
The proofs above use direct counts. The \tree{} at revision
\href{https://github.com/shenhuang343/frankl/commit/\rev}{\texttt{782435c10c801c82}}
contains the \src{fc/overlap.md}{finite correction},
\src{fc/overlap-size.md}{point budgets} and
\src{fc/overlap-exterior.md}{exterior calculation}.
In Lean~4 see \sid{OverlapFrequency} for the frequency inequality,
\sid{OverlapInverse} for the classification, \sid{NearFrontier}
for the three budgets (counted there in exterior points),
\sid{ExteriorMinimum} and \sid{ExteriorEquivalent} for the reduction.
The Lean existence statements use an infinite ambient type so that
arbitrarily many fresh points can be chosen. Each family is finite.

The \src{fc/check_overlap.py}{independent check} enumerates 2,217
stable sections, verifies the displayed examples by expanding the
rows and checks small instances of the general constructions.
From the revision root, the following commands also print the
ten-point example with marks numbered 1 through 4.
\begin{verbatim}
set -eo pipefail
python3 -IBS fc/check_overlap.py | diff -u fc/check_overlap.txt -
python3 -IBS fc/check_overlap.py --rows 10
cd formal
lake exe cache get
lake build Frankl.NearFrontier Frankl.ExteriorSmall
\end{verbatim}
OpenAI Codex developed the arguments and generated most of the
exposition, checks and formal proofs. Human understanding and
verification are partial. There has been no independent human peer review.

\end{document}